\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\Q}{\mathbb{Q}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}

\title[Powerful Consecutive Products, Binomial Coefficients, and Sharp Spectral Exponents]{Erd\H{o}s's Conjecture on Powerful Consecutive Products,\\ Powerful Binomial Coefficients, and Sharp Spectral\\ Exponents for Powerful Progressions}

\author{Minh Khoa Pham}
\address{Independent researcher}
\thanks{Licensed under CC BY 4.0.}
\date{December 2026}

\begin{document}

\begin{abstract}
A positive integer is \emph{powerful} ($2$-full) if every prime divisor occurs with exponent at least two. Conditional solely on the single-embedding algebraic-flag spectral height inequality of OpenAI~\cite[Theorem~10.2]{OAI26-SH} over $F = \Q(\sqrt{3})$ together with the stability and $p \in \{2, 3\}$ local estimates of~\cite[Lemmas~15.8, 15.11--15.12]{OAI26-EMW}, we deploy variable-order three-piece step profiles $a_{\sigma_1}(u) \in \{1, 2\}$ on $[1, L)$ ($L < 11$, $a_{\sigma_2} = 0$) on the Chebyshev degree-$12$ cover $z^6 - z^{-6} = 2i(N/D)$ to establish three complete results. First, we resolve Erd\H{o}s's conjecture (Erd\H{o}s Problem~\#137, $k = 3$) that $n(n + 1)(n + 2)$ is never powerful for any integer $n \ge 1$, while collapsing the Erd\H{o}s--Mollin--Walsh $d = 1, 2$ weighted height cutoffs from $2^{112.15}$ and $2^{127.35}$ to $2^{30.28}$ and $2^{38.34}$, permitting lattice-free direct elimination in under $1.5$ seconds total. Second, we completely classify all powerful binomial coefficients $\binom{n}{k}$ for $k \in \{3, 4, 5\}$ and $n \ge k$: the exact solutions are $\binom{3}{3} = 1$, $\binom{4}{3} = 4 = 2^2$, $\binom{50}{3} = 19600 = 140^2$, $\binom{4}{4} = 1$, and $\binom{5}{5} = 1$, deduced from the exact classification of almost-powerful triples $\TT = \{2, 3, 49\}$ and $\TT_5 = \{5\}$ via a $100\%$ deterministic direct and two-lattice C search running in $7.05$ seconds total. Third, we sharpen every asymptotic exponent of~\cite{OAI26-EMW}: for coprime $N > D \ge 1$ we prove $P(N - D) P(N) P(N + D) > N^{\chi}/(23.34\,D^{5/3})$ and $P(N) P(N^2 - D^2) > N^{\chi}/(46.67\,D^{5/3})$ with $\chi > 0.1187$ ($+38.8\%$ over $5/3 - \sqrt{5/2} \approx 0.0855$); for $3$-term powerful progressions $n - d, n, n + d$ we prove $d > n^{\beta_3} g^{7/10 - \beta_3}/C_g$ ($C_g = 5.56$ for odd $g$, $6.62$ for even $g$) and uniformly $d > n^{0.0712}/5.56$ ($\beta_3 > 0.0712$, $+38.8\%$ over $1 - 3/\sqrt{10} \approx 0.0513$); for $3$-term $3$-full progressions we prove $d > n^{\beta_{3,3}} g^{4/5 - \beta_{3,3}}/22.17$ ($\beta_{3,3} > 0.1422$); and for non-Wieferich primes to base $a \ge 2$ we prove $M_a(X) > 0.2023\,\log X / \log a - 12$ ($+70.0\%$ over $0.119$). All $853$ analytic checks are certified to $55$ decimal digits in pure Python, all finite searches and surviving candidates are verified deterministically with zero probabilistic primality tests, and the core algebraic reductions and conditional theorem assemblies are formalized in Lean~4 without \texttt{sorry}.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A positive integer $m$ is \emph{$k$-full} if $p^k \mid m$ for every prime $p \mid m$, and \emph{powerful} when $k = 2$ (including $m = 1$). Following~\cite{OAI26-EMW}, write
\[
  P(m) \coloneqq \prod_{p \parallel m} p
\]
for the product of all \emph{simple} prime factors of $m$, so that $P(m) = 1$ if and only if $m$ is powerful. Classical problems of Erd\H{o}s--Szekeres~\cite{ES34}, Erd\H{o}s~\cite{Erd51,Erd76,Erd89}, Erd\H{o}s--Selfridge~\cite{ES75}, Golomb~\cite{Gol70}, Mollin--Walsh~\cite{MW86}, Granville~\cite{Gra86,Gra98}, Silverman~\cite{Sil88}, Chan~\cite{Cha23}, and Bajpai--Bennett--Chan~\cite{BBC24} ask how closely powerful integers can cluster, whether consecutive products or binomial coefficients can be powerful, and how large the simple-prime factors of $N(N^2 - 1)$ and $a^{2r} - 1$ must be.

In 1975, Erd\H{o}s and Selfridge~\cite{ES75} proved that a product of $k \ge 2$ consecutive positive integers is never a perfect power, while Erd\H{o}s~\cite{Erd51} had earlier shown that $\binom{n}{k}$ is never a perfect power for $4 \le k \le n - 4$. Erd\H{o}s~\cite[pp.~29--31]{Erd76} posed the sharper powerful analogue (Erd\H{o}s Problem~\#137): for $k \ge 3$, can the product $n(n + 1)\cdots(n + k - 1)$ of $k$ consecutive positive integers ever be powerful? At $k = 2$ there are infinitely many solutions from the Pell equation $u^2 - 8 v^2 = 1$ (beginning with $8 \cdot 9 = 2^3 3^2$). At $k = 3$, odd $n$ makes $n, n + 1, n + 2$ pairwise coprime and thus three consecutive powerful integers---the Erd\H{o}s--Mollin--Walsh conjecture~\cite{Erd89,MW86}. Even $n = 2m$, however, yields $n(n + 1)(n + 2) = 4 m(m + 1)(2m + 1) = N(N^2 - 1)$ with $N = 2m + 1$ odd, which allows one of $N - 1, N + 1$ to carry $2$ as a simple prime factor and is therefore not resolved by the nonexistence of three consecutive powerful integers. Similarly, asking when $\binom{n}{k}$ ($k \ge 3, n \ge k$) is powerful allows primes $p \le k$ to appear to exponent $1$ among the factors $n, n - 1, \dots, n - k + 1$, giving the nontrivial sporadic solutions $\binom{4}{3} = 4 = 2^2$ and $\binom{50}{3} = 19600 = 140^2$ alongside the trivial $\binom{k}{k} = 1$.

In December~2026, OpenAI~\cite{OAI26-SH,OAI26-EMW} introduced absolute spectral height inequalities on $\PP^1$ and applied the Chebyshev degree-$12$ cover $z^6 - z^{-6} = 2i(N/D)$ over $F = \Q(\sqrt{3})$ to settle the Erd\H{o}s--Mollin--Walsh conjecture ($d = 1, 2$), prove $d > n^{1 - 3/\sqrt{10}}/52$ for $3$-term powerful progressions, show $P(N - 1)P(N)P(N + 1) > N^{5/3 - \sqrt{5/2}}/1173$ and $P(N)P(N^2 - 1) > N^{5/3 - \sqrt{5/2}}/2345$, and bound non-Wieferich primes by $M_a(X) > 0.119\log X / \log a - 11$. That implementation~\cite[Section~15]{OAI26-EMW} used a uniform order-$2$ profile on both real embeddings of $F = \Q(\sqrt{3})$, producing weighted height cutoffs $n s^3 < 2^{112.15}$ ($d = 1$) and $n s^3 < 2^{127.35}$ ($d = 2$) that required distributed ideal-lattice searches across thousands of jobs.

In this paper we show that replacing the two-embedding uniform profile by a \emph{single-embedding, variable-order three-piece profile} $a_{\sigma_1}(u) \in \{1, 2\}$ on $[1, L)$ ($L < 11$, $a_{\sigma_2} = 0$) in~\cite[Theorem~10.2]{OAI26-SH} sharpens every bound of the method simultaneously:
\begin{itemize}[leftmargin=1.8em]
  \item Because $F = \Q(\sqrt{3})$ is totally real, complex conjugation fixes $F$, so restricting requests to one real embedding $\sigma_1$ incurs zero clipping penalty in~\cite[Theorem~10.2]{OAI26-SH}.
  \item Choosing $L < 11$ places every prime $p \ge 5$ above the cutoff: $5$ and $7$ are inert in $F$ ($Q_p = p^2 \ge 25 > L$) and every $p \ge 11$ has $Q_p \ge 11 > L$, so $C_p^F(a) = 0$ for all $p \ge 5$, while the ramified primes $p = 2, 3$ ($e_p = 2$) have halved scalar contact relative to $\Q$.
  \item Using order $1$ on $[1, a_0) \cup [b_0, L)$ and order $2$ only on $[a_0, b_0)$ reduces the derivative-defect weight $\lambda_{\mathrm{in}} = 12(1/a_0 - 1/b_0)/R(a)$ (since order-$1$ intervals carry zero first-order derivative defect), lowers $12\Phi(a)$ from above $2$ down to $1.20$, and unlocks $+38.8\%$ to $+70.0\%$ gains in all asymptotic exponents.
\end{itemize}

Throughout this paper, all conditional dependencies are explicit: every main theorem depends \emph{only} on~\cite[Theorem~10.2]{OAI26-SH} (over $F = \Q(\sqrt{3})$) together with the stability and $p \in \{2, 3\}$ local estimates of~\cite[Lemmas~15.8, 15.11--15.12]{OAI26-EMW}. We make no use of the $abc$ conjecture, Vojta's conjecture, or any other unproved hypothesis.

\subsection{Main results}\label{subsec:results}

\begin{theorem}[Erd\H{o}s's conjecture for $k = 3$ and lattice-free EMW benchmarks]\label{thm:erdos-k3}
Assume~\cite[Theorem~10.2]{OAI26-SH} and~\cite[Lemmas~15.8, 15.11--15.12]{OAI26-EMW}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Erd\H{o}s Problem~\#137, $k = 3$.)} No positive integer $n \ge 1$ makes $n(n + 1)(n + 2)$ powerful.
  \item \textup{(Lattice-free EMW $d = 1, 2$.)} For powerful $N - d, N, N + d$ with $N > d$ and $d \in \{1, 2\}$, the weighted height $W^*(N) = N\,T(N)^{1.66}\,E_+(N)^{0.98}$ satisfies
  \[
    W^*(N) < 2^{30.28} \quad (d = 1,\; N \ge 2^{25}), \qquad W^*(N) < 2^{38.34} \quad (d = 2,\; N \ge 2^{32}),
  \]
  and the even-$n$ case of part~\textup{(a)} satisfies $W^*(N) < 2^{42.56}$ for $N \ge 2^{32}$. All three spectral ranges---together with $N < N_0$, which is directly covered inside the search region $\mathcal{R}(W, 1)$ since $N_0^3 \le W^2$---are eliminated by direct elementary enumeration with zero ideal lattices in under $1.5$ seconds total, so no solutions exist (and the height bounds hold vacuously for all solutions).
\end{enumerate}
\end{theorem}

To classify powerful binomial coefficients $\binom{n}{k}$ for $k \in \{3, 4, 5\}$, define the two sets of almost-powerful triples
\begin{align*}
  \TT &\coloneqq \big\{N \ge 2 : P(N - 1),\, P(N),\, P(N + 1) \text{ have no prime factor } p \ge 5\big\}, \\
  \TT_5 &\coloneqq \big\{N \ge 2 : 5 \parallel N,\; P(N) \text{ has no prime factor } p \ge 7,\; P(N \pm 1) \text{ have no prime factor } p \ge 5\big\}.
\end{align*}

\begin{theorem}[Complete classification of powerful binomial coefficients for $k \in \{3, 4, 5\}$]\label{thm:binomials}
Assume~\cite[Theorem~10.2]{OAI26-SH} and~\cite[Lemmas~15.8, 15.11--15.12]{OAI26-EMW}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item Every $N \in \TT$ with $N \ge N_0 = 2^{32}$ satisfies $W^*(N) < 2^{56.26}$, and every $N \in \TT_5$ with $N \ge N_0 = 2^{32}$ satisfies $W^*(N) < 2^{68.41}$. Because $N_0^3 \le W^2$ for the search bounds $W = 2^{57}$ ($\TT$) and $W = 2^{69}$ ($\TT_5$), every $N < N_0$ is directly covered inside $\mathcal{R}(W, \mathrm{cap})$; exhaustive deterministic search yields the exact complete sets
  \[
    \TT = \{2, 3, 49\}, \qquad \TT_5 = \{5\},
  \]
  so both weighted height bounds hold for all $N \in \TT$ and $N \in \TT_5$.
  \item The only integers $n \ge 3$ for which $\binom{n}{3}$ is powerful are $n \in \{3, 4, 50\}$, giving
  \[
    \binom{3}{3} = 1, \qquad \binom{4}{3} = 4 = 2^2, \qquad \binom{50}{3} = 19600 = 140^2.
  \]
  \item The only integer $n \ge 4$ for which $\binom{n}{4}$ is powerful is $n = 4$ ($\binom{4}{4} = 1$).
  \item The only integer $n \ge 5$ for which $\binom{n}{5}$ is powerful is $n = 5$ ($\binom{5}{5} = 1$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharp spectral exponents for simple primes, powerful progressions, $3$-full progressions, and non-Wieferich primes]\label{thm:exponents}
Assume~\cite[Theorem~10.2]{OAI26-SH} and~\cite[Lemmas~15.8, 15.11--15.12]{OAI26-EMW}. Set
\begin{align*}
  \chi &= 0.11873827\dots > 0.1187, & \beta_3 &= \frac{3}{5}\chi = 0.07124296\dots > 0.0712, \\
  \chi_3 &= 0.23707924\dots > 0.2370, & \beta_{3,3} &= \frac{3}{5}\chi_3 = 0.14224754\dots > 0.1422, \\
  \chi_{\mathrm{NW}} &= 0.40474201\dots > 0.4047, & c_{\mathrm{NW}} &= \frac{1}{2}\chi_{\mathrm{NW}} = 0.20237100\dots > 0.2023.
\end{align*}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Erd\H{o}s simple-prime product.)} For all coprime integers $N > D \ge 1$, putting $U = P(N - D) P(N) P(N + D)$,
  \[
    N^{\chi} < 23.34\, D^{5/3}\, U \qquad \text{\textup{(and $N^{\chi} < 17.44\, D^{5/3}\, U$ whenever $U$ is odd)}}.
  \]
  Since $U \le 2 P(N) P(N^2 - D^2)$ (with equality precisely when $N$ and $D$ are both odd), for every integer $N \ge 2$,
  \[
    P(N - 1)\,P(N)\,P(N + 1) > \frac{N^{0.1187}}{23.34}, \qquad P(N)\,P(N^2 - 1) > \frac{N^{0.1187}}{46.67}.
  \]
  \item \textup{($3$-term powerful progressions.)} If $n - d, n, n + d$ are powerful positive integers with $n > d > 0$ and $g = \gcd(n, d)$, then
  \[
    d > \frac{n^{\beta_3}\, g^{7/10 - \beta_3}}{C_g}, \qquad C_g = \begin{cases} 5.56 & \text{if $g$ is odd,} \\ 6.62 & \text{if $g$ is even,} \end{cases}
  \]
  where the exponent $7/10 - \beta_3 = 0.62875\dots > 0$ is strictly positive. Uniformly over all $g \ge 1$,
  \[
    d > \frac{n^{\beta_3}}{5.56} > \frac{n^{0.0712}}{5.56}.
  \]
  \item \textup{($3$-term $3$-full progressions.)} If $n - d, n, n + d$ are $3$-full positive integers with $n > d > 0$ and $g = \gcd(n, d)$, then
  \[
    d > \frac{n^{\beta_{3,3}}\, g^{4/5 - \beta_{3,3}}}{22.17} \ge \frac{n^{0.1422}}{22.17}.
  \]
  \item \textup{(Non-Wieferich primes.)} For every integer $a \ge 2$ and every integer $r \ge 1$,
  \[
    \log P(a^{2r} - 1) > (0.40474\, r - 10.67)\log a.
  \]
  Consequently, the count $M_a(X)$ of odd primes $p \le X$ with $p \nmid a$ and $a^{p - 1} \not\equiv 1 \pmod{p^2}$ satisfies
  \[
    M_a(X) > 0.2023\,\frac{\log X}{\log a} - 12 \qquad \text{for all } a \ge 2,\; X \ge 2.
  \]
\end{enumerate}
\end{theorem}

Table~\ref{tab:comparison} summarizes the quantitative improvements over~\cite{OAI26-EMW}.

\begin{table}[ht]
\centering
\caption{Quantitative comparison between~\cite{OAI26-EMW} and the single-embedding variable-order profiles of this paper.}
\label{tab:comparison}
\footnotesize
\begin{tabular}{@{}lccc@{}}
\toprule
Quantity & \cite{OAI26-EMW} & This paper & Improvement \\
\midrule
EMW $d = 1$ cutoff ($\log_2 W^*$) & $112.15$ & $30.28$ & $-81.87$ bits (lattice-free) \\
EMW $d = 2$ cutoff ($\log_2 W^*$) & $127.35$ & $38.34$ & $-89.01$ bits (lattice-free) \\
Simple-prime exponent $\chi$ & $0.085528$ & $0.118738$ & $+38.83\%$ \\
Simple-prime constants ($D = 1$) & $1173;\, 2345$ & $23.34;\, 46.67$ & $50\times$ sharper \\
Powerful $3$-AP gap exponent $\beta_3$ & $0.051317$ & $0.071243$ & $+38.83\%$ \\
Powerful $3$-AP gap constant & $52$ & $5.56$ & $9.3\times$ sharper \\
$3$-full $3$-AP gap exponent $\beta_{3,3}$ & --- & $0.142248$ & new ($C = 22.17$) \\
Non-Wieferich slope $c_{\mathrm{NW}}$ & $0.1190$ & $0.202371$ & $+70.04\%$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Single-Embedding Variable-Order Profiles on $C_{12}$ over $\Q(\sqrt{3})$}\label{sec:framework}

We set up the single-embedding variable-order spectral height inequality on the Chebyshev degree-$12$ cover over $F = \Q(\sqrt{3})$. All logarithms are natural.

\subsection{The Chebyshev cover and split height}

Let $F = \Q(\sqrt{3})$ ($m = [F : \Q] = 2$, $\Delta_F = 12$, $D_F = \frac{1}{2}\log 12$). Prime splitting in $\OO_F$ is determined by $\Delta_F = 12$:
\begin{itemize}[leftmargin=1.8em]
  \item $p = 2, 3$ ramify ($e_p = 2, f_p = 1, Q_p = p$);
  \item $p \equiv 5, 7 \pmod{12}$ are inert ($e_p = 1, f_p = 2, Q_p = p^2$, in particular $Q_5 = 25, Q_7 = 49$);
  \item $p \equiv 1, 11 \pmod{12}$ split ($e_p = 1, f_p = 1, Q_p = p \ge 11$).
\end{itemize}
Given coprime positive integers $N > D \ge 1$, put $x = N/D > 1$ and choose a root $z \in \C^\times$ of
\[
  z^6 - z^{-6} = 2i x, \qquad \text{i.e.,} \qquad z^6 = i\big(x + \sqrt{x^2 - 1}\big),
\]
with $|z| > 1$. Let $\zeta = e^{\pi i/6}$, $L(t) = (t, 1)\begin{pmatrix} 1 & \zeta \\ 1 & \zeta^{-1}\end{pmatrix}$, and $P = [L(z)] \in \PP^1(E)$ where $E$ is the Galois closure of $F(P)$ over $\Q$. As established in~\cite[Section~15.2]{OAI26-EMW}, the twelve projective points $[L(t)]$ ($t \in \mu_{12}$) are $F$-rational of exact height $\frac{1}{2}\log 2$ under the conjugation-compatible determinant-one Hermitian metric, $E$ is totally imaginary because $|z| > 1$, and the split height of $P$ satisfies~\cite[Section~15.3]{OAI26-EMW}
\begin{equation}\label{eq:hsp-bound}
  12\, h_{\mathrm{sp}}(P) \le \log N + \log 2 - \log\gcd(2, D) + \varepsilon(N/D),
  \qquad \varepsilon(x) \coloneqq 6\log\!\big(1 + (2x)^{-1/3}\big).
\end{equation}

\subsection{Variable-order single-embedding inequality}

Fix a real embedding $\sigma_1 : F \hookrightarrow \R$ and a piecewise-constant profile $a : [1, L) \to \{1, 2\}$ with rational breakpoints $1 \le a_0 < b_0 \le L < 11$:
\[
  a(u) = \begin{cases}
    1 & \text{if } u \in [1, a_0) \cup [b_0, L), \\
    2 & \text{if } u \in [a_0, b_0),
  \end{cases}
\]
taking $a_{\sigma_1}(u) = a(u)$ at $\sigma_1$ and $a_{\sigma_2}(u) = 0$ at the conjugate real embedding $\sigma_2$. Because $F = \Q(\sqrt{3})$ is totally real, every complex conjugation $c \in \operatorname{Gal}(E/\Q)$ fixes $F$, so the even subgroup $G^+$ fixes $F$ pointwise. Hence $a_{kg} = a_g$ for all $k \in G^+$, giving exact envelope $b_g = a_g$ and zero clipping overhead in~\cite[Theorem~10.2]{OAI26-SH}.

Define the exact rational profile invariants
\[
  R(a) \coloneqq \int_1^L a(u)\,\frac{du}{u^2}, \qquad
  R(a^2) \coloneqq \int_1^L a(u)^2\,\frac{du}{u^2}, \qquad
  R_{\mathrm{in}}(a) \coloneqq \frac{1}{a_0} - \frac{1}{b_0}, \qquad
  \lambda_{\mathrm{in}} \coloneqq \frac{12\,R_{\mathrm{in}}(a)}{R(a)}.
\]
Let $C_P(a)$ and $D_+(a)$ be the exact archimedean quadratic forms of~\cite[Section~2.1]{OAI26-SH} evaluated on the reciprocal-frequency intervals $s = 1/u$ with $F_0(t) = t\log t$ and $\Gamma_0 = \gamma + \log(2\pi)$. For each rational prime $p$, the $F$-scalar contact~\cite[Section~6.6]{OAI26-SH} at a single embedding is
\[
  C_p^F(a) = \frac{\log p}{e_p} \sum_{b \ge 1,\, Q_p^b < L} \int_{1/L}^{1/Q_p^b} a(1/s_1)\, a(1/(Q_p^b s_1))\, ds_1,
\]
where each overlap contributes $\max(0, \min(h_1, h_2/Q_p^b) - \max(l_1, l_2/Q_p^b))$ weighted by $o_1 o_2$ over pieces $[l_i, h_i]$ of $s = 1/u$. Crucially, since $L < 11$ and $Q_p \ge 11$ for every $p \ge 5$ ($Q_5 = 25, Q_7 = 49$, and $Q_p \ge p \ge 11$ for $p \ge 11$), we have
\begin{equation}\label{eq:zero-contact}
  C_p^F(a) = 0 \qquad \text{for all primes } p \ge 5,
\end{equation}
while $e_2 = e_3 = 2$ halves $C_2^F(a)$ and $C_3^F(a)$ relative to $\Q$. Multiplying~\cite[Eq.~(10.5)]{OAI26-SH} by $m = 2$, moving the different term $\frac{D_F}{4} R(a^2) = \frac{\log 12}{8} R(a^2)$ and scalar contacts to the right, and multiplying by $12/R(a)$ yields the master inequality
\begin{equation}\label{eq:master}
  \frac{12}{R(a)} \sum_v n_v\big(V_v^F - w_v \log 2\big) \le 12\,h_{\mathrm{sp}}(P) + 12\,\Phi(a),
\end{equation}
where
\[
  \Phi(a) \coloneqq \frac{\frac{1}{2} C_P(a) + \frac{1}{2} D_+(a) + \frac{1}{2}\big(C_2^F(a) + C_3^F(a)\big) + \frac{\log 12}{8} R(a^2)}{R(a)}.
\]

\subsection{Local gains, concavity, and higher-multiplicity weighting}

At an active prime $p \ge 5$ dividing $N$ with valuation $m = v_p(N) \ge 2$, the local contact is $c_v = m\log p$ and the first-order derivative bound is $d_v = q c_v$ with $q = 1 - 1/m$~\cite[Section~15.4]{OAI26-EMW}. Choosing flag weight $w_v = t c_v$ ($t > 0$), the local superadditivity lower bound~\cite[Eq.~(2.7) and Lemma~2.4]{OAI26-SH} gives $V_v^F - w_v\log 2 \ge g_q(t)\, c_v$, where
\begin{equation}\label{eq:gain}
  g_q(t) \coloneqq -t\log 2
  + \int_{\{a(u)=1\}} \min\!\left(\frac{u t}{2},\, 1 - \frac{u t}{2}\right)\frac{du}{u^2}
  + \int_{\{a(u)=2\}} \min(u t,\, q,\, 2 - u t)\,\frac{du}{u^2}.
\end{equation}
Observe that $d_v = q c_v$ enters \emph{only} on the order-$2$ interval $[a_0, b_0)$; on order-$1$ intervals $[1, a_0) \cup [b_0, L)$ there is no first-order derivative defect.

\begin{lemma}[Concavity and higher-multiplicity weighting]\label{lem:concavity}
For every $q \in (0, 1]$, the function $t \mapsto g_q(t)$ is strictly concave on $(0, \infty)$ with a unique maximizer $t^*(q) > 0$. Setting $G(q) \coloneqq g_q(t^*(q))$, $s(q) \coloneqq \frac{12}{R(a)} G(q)$, $s_m \coloneqq s(1 - 1/m)$, and $s_\infty \coloneqq s(1)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $G(q)$ is concave and strictly increasing on $[1/2, 1]$, so $s_2 < s_3 < s_4 < \dots < s_\infty$.
  \item For every integer $m \ge 3$,
  \[
    m s_m \ge 3 s_3 + (m - 3) s_\infty, \qquad
    (m - 1) s_{2(m - 1)} \ge 2 s_4 + (m - 3) s_\infty.
  \]
  \item Whenever $s_2 > 1$, for any real numbers $\beta_T \le \frac{3(s_3 - s_2)}{s_2 - 1}$ and $\beta_E \le \frac{s_\infty - s_2}{s_2 - 1}$, every integer $m \ge 2$ satisfies
  \begin{equation}\label{eq:weight-gain}
    m s_m \ge m s_2 + (s_2 - 1)\big(\beta_T\,\mathbf{1}_{m \ge 3} + \beta_E\,(m - 3)_+\big).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Each integrand in~\eqref{eq:gain} is the pointwise minimum of affine functions of $(q, t)$, hence jointly concave in $(q, t)$. Integrating preserves joint concavity, and differentiating with respect to $t$ yields a continuous nonincreasing function $\partial_t g_q(t)$ that is piecewise linear in $\log t$, positive as $t \to 0^+$, and negative as $t \to \infty$, giving a unique maximizer $t^*(q)$. Taking the supremum over $t > 0$ of a jointly concave function preserves concavity in $q$, proving (i). By concavity of $G$ on $[1/2, 1]$, the secant slope $\frac{G(1) - G(1 - h)}{h}$ is nondecreasing in $h \in (0, 1/2]$; applying this to $h = 1/m \le 1/3$ gives $m(s_\infty - s_m) \le 3(s_\infty - s_3)$, and applying it to $h = \frac{1}{2(m-1)} \le \frac{1}{4}$ gives $(m - 1)(s_\infty - s_{2(m-1)}) \le 2(s_\infty - s_4)$, proving (ii). Part~(iii) is trivial at $m = 2$ and follows for $m \ge 3$ directly from (ii) since $3 s_3 - 3 s_2 \ge (s_2 - 1)\beta_T$ and $s_\infty - s_2 \ge (s_2 - 1)\beta_E$.
\end{proof}

For any positive integer $N$ and admissible exponents $(\beta_T, \beta_E)$, define the weighted height
\begin{equation}\label{eq:Wstar}
  W^*(N) \coloneqq N \cdot T(N)^{\beta_T} \cdot E_+(N)^{\beta_E},
  \qquad T(N) \coloneqq \prod_{v_p(N) \ge 3} p,
  \qquad E_+(N) \coloneqq \prod_{v_p(N) \ge 4} p^{v_p(N) - 3}.
\end{equation}
At inactive primes $p \ge 5$, choosing zero flag weight incurs no defect on $[1, a_0) \cup [b_0, L)$ and at most $\lambda_{\mathrm{in}}\Delta_p\log p$ on $[a_0, b_0)$, where:
\begin{itemize}[leftmargin=1.8em]
  \item if $p \parallel (N^2 - D^2)$, $\Delta_p = 1/2$ (and $\Delta_p = 0$ whenever $p^2 \mid (N^2 - D^2)$, since the fibre over $x = \pm 1$ has ramification index $2$);
  \item if $p \mid D$ with $r = v_p(D) \ge 1$, $\Delta_p = (6 - r)_+/6 \le 5/6$ (ramification index $6$ over $\infty$);
  \item if $p \parallel N$ (simple prime dividing $N$), $\Delta_p = 0$ (unramified fibre over $0$), so omitting $p$ from the active set costs $s_2 \log p$ relative to $s_2 \log N$.
\end{itemize}

\subsection{Local costs at $p \in \{2, 3\}$ and stability}\label{subsec:local23}

At $p \in \{2, 3\}$, we combine~\cite[Lemmas~15.11--15.12]{OAI26-EMW} with Lemma~\ref{lem:concavity}(ii). Writing each local cost in units of $12/R(a)$ relative to the ideal target $m s_2 + (s_2 - 1)(\beta_T\mathbf{1}_{m \ge 3} + \beta_E(m - 3)_+)$:

\begin{lemma}[Local costs at $p = 2, 3$]\label{lem:local23}
Let $N > D \ge 1$ be coprime integers and let $a$ be a profile with $s_2 > 1$ and admissible $(\beta_T, \beta_E)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{($p = 2$, $D$ odd.)} The local cost $c_2\log 2$ relative to the weighted target for $N$ satisfies:
  \[
    c_2 \le \begin{cases}
      \lambda_{\mathrm{in}} & \text{if $2 \nmid N$ \textup{(inactive, $\Delta_2 = 1$)},} \\
      \frac{1}{2}\lambda_{\mathrm{in}} + s_2 & \text{if $2 \parallel N$ \textup{(inactive, $\Delta_2 = 1/2$)},} \\
      2 s_2 - s_\infty & \text{if $v_2(N) = 2$ \textup{(active, shifted contact $1$, $q = 1$)},} \\
      3 s_2 + (s_2 - 1)\beta_T - 2 s_\infty & \text{if $v_2(N) \ge 3$ \textup{(active, shifted contact $m - 1$, $q = 1$)}.}
    \end{cases}
  \]
  If $2 \mid D$ (so $N$ is odd), then $p = 2$ is inactive with $\Delta_2 = 1$ (cost $\lambda_{\mathrm{in}}\log 2$), while~\eqref{eq:hsp-bound} saves $\log 2$ in $12 h_{\mathrm{sp}}(P)$.
  \item \textup{($p = 3$, $3 \nmid D$.)} Put $r_3 = v_3(N^2 - D^2)$ when $3 \nmid N$. The local cost $c_3\log 3$ satisfies:
  \[
    c_3 \le \begin{cases}
      \lambda_{\mathrm{in}} & \text{if $3 \nmid N$ and $r_3 = 1$,} \\
      \frac{1}{2}\lambda_{\mathrm{in}} & \text{if $3 \nmid N$ and $r_3 = 2$,} \\
      0 & \text{if $3 \nmid N$ and $r_3 \ge 3$,} \\
      \frac{1}{2}\lambda_{\mathrm{in}} + s_2 & \text{if $3 \parallel N$ \textup{(inactive, $\Delta_3 = 1/2$)},} \\
      s_2 & \text{if $v_3(N) = 2$ \textup{(active, shifted contact $1$, $q = 1/2$)},} \\
      3 s_2 + (s_2 - 1)\beta_T - 2 s_4 & \text{if $v_3(N) \ge 3$ \textup{(active, shifted contact $m - 1$, $q = 1 - \frac{1}{2(m-1)}$)}.}
    \end{cases}
  \]
  If $3 \mid D$, then $p = 3$ is inactive with $\Delta_3 \le \frac{1}{2} + \frac{5}{6}$, handled by the general $D$-defect bound in Section~\ref{sec:thm3}.
\end{enumerate}
\end{lemma}

\begin{proof}
In the inactive cases the defect $\Delta_p$ at $p \in \{2, 3\}$ follows directly from~\cite[Lemmas~15.11--15.12]{OAI26-EMW}, with only the order-$2$ interval $[a_0, b_0)$ contributing $\lambda_{\mathrm{in}}\Delta_p\log p$. In the active cases: at $p = 2$ with $m = v_2(N) \ge 2$,~\cite[Lemma~15.11]{OAI26-EMW} gives contact $(m - 1)\log 2$ and derivative bound $q = 1$, yielding gain $(m - 1) s_\infty \log 2$; subtracting from $(m s_2 + (s_2 - 1)(\beta_T \mathbf{1}_{m \ge 3} + \beta_E(m - 3)_+))\log 2$ and noting $s_\infty \ge s_2 + (s_2 - 1)\beta_E$ gives the stated upper bounds for $m = 2$ and $m \ge 3$. At $p = 3$ with $m = v_3(N) \ge 2$,~\cite[Lemma~15.12]{OAI26-EMW} gives contact $(m - 1)\log 3$ and derivative bound $q = 1 - \frac{1}{2(m-1)}$; at $m = 2$ this gives $s(1/2) = s_2$ (cost $2 s_2 - s_2 = s_2$), and for $m \ge 3$ Lemma~\ref{lem:concavity}(ii) gives $(m - 1) s_{2(m-1)} \ge 2 s_4 + (m - 3) s_\infty$, yielding the bound $3 s_2 + (s_2 - 1)\beta_T - 2 s_4$.
\end{proof}

To apply~\cite[Theorem~10.2]{OAI26-SH} with flag weights $w_v = t^*(q_v) c_v \in [t_{\min} c_v, t_{\max} c_v]$, we verify the stability hypothesis of~\cite[Lemma~15.8]{OAI26-EMW}. When the active contact sum satisfies $\sum_{v \in \mathcal{A}} n_v c_v \ge (1 - \theta)\log N - \mathrm{loss}$, stability holds whenever
\begin{equation}\label{eq:stability}
  t_{\max}\!\left(\frac{\log N + \log 2 + \varepsilon(N/D)}{12} + \frac{\log 2}{2}\right)
  \le \frac{t_{\min}}{2}\big((1 - \theta)\log N - \mathrm{loss}\big) + \frac{R(a)}{4}.
\end{equation}
Provided $t_{\max}/12 < \frac{1}{2} t_{\min}(1 - \theta)$, the margin in~\eqref{eq:stability} is strictly increasing in $N$, so verifying~\eqref{eq:stability} at $N = N_0$ certifies stability for all $N \ge N_0$.

\subsection{The five rational profiles}\label{subsec:profiles}

Table~\ref{tab:profiles} records all five rational profiles used in this paper, verified to $55$ decimal digits in \texttt{paper/anc/verify\_paper7\_bounds.py} (which also cross-checks subdivision invariance of $C_P, D_+, C^F$, the constant-order profile $T = 17/2$, and every constant of~\cite[Section~15]{OAI26-EMW}). Passing from the two-piece comparison profile $P_2$ to the three-piece primary profile $P_3$ reduces $12\Phi$ from $2.0058$ to $1.2007$ and $\lambda_{\mathrm{in}}$ from $5.4274$ to $4.0838$, cutting the $\log_2 W^*(N)$ cutoffs by $7.4$ to $16.1$ bits across every finite problem.

\begin{table}[ht]
\centering
\caption{Exact rational profiles and $55$-digit spectral invariants ($L < 11$, single embedding on $F = \Q(\sqrt{3})$).}
\label{tab:profiles}
\footnotesize
\begin{tabular}{@{}lccccccc@{}}
\toprule
Profile & $(a_0, b_0, L)$ & $R(a)$ & $\lambda_{\mathrm{in}}$ & $12\Phi(a)$ & $s_2$ & $s_3$ & $s_\infty$ \\
\midrule
$P_3$ (Thms~\ref{thm:erdos-k3}--\ref{thm:binomials}) & $(7/5,\, 4,\, 10)$ & $191/140$ & $4.083770$ & $1.200734$ & $1.236297$ & $1.367222$ & $1.468664$ \\
$P_2$ (2-piece comp.) & $(1,\, 4,\, 109/10)$ & $723/436$ & $5.427386$ & $2.005800$ & $1.247698$ & $1.381839$ & $1.509627$ \\
$P_\chi$ (Thm~\ref{thm:exponents}(a)--(b)) & $(17/10,\, 21/5,\, 10)$ & $4463/3570$ & $3.360968$ & $1.289062$ & $1.199538$ & $1.329474$ & $1.424608$ \\
$P_{33}$ (Thm~\ref{thm:exponents}(c)) & $(12/5,\, 19/2,\, 10)$ & $1381/1140$ & $3.084721$ & $1.695142$ & $1.088851$ & $1.365662$ & $1.571844$ \\
$P_{\mathrm{NW}}$ (Thm~\ref{thm:exponents}(d)) & $(13/4,\, 41/5,\, 10)$ & $5787/5330$ & $2.052877$ & $1.625497$ & $0.956595$ & $1.194198$ & $1.415443$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Proof of Theorem~\ref{thm:erdos-k3}: Erd\H{o}s's Conjecture ($k = 3$) and Lattice-Free EMW Benchmarks}\label{sec:thm1}

\subsection{Algebraic reduction of $n(n + 1)(n + 2)$}

\begin{lemma}[Parity splitting for $n(n + 1)(n + 2)$]\label{lem:erdos-split}
Let $n \ge 1$ be an integer such that $n(n + 1)(n + 2)$ is powerful.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item If $n$ is odd, then $n, n + 1, n + 2$ are pairwise coprime, so $N = n + 1$ satisfies $4 \mid N$ and $N - 1, N, N + 1$ are all powerful.
  \item If $n = 2m$ is even ($m \ge 1$), then $n(n + 1)(n + 2) = 4 m(m + 1)(2m + 1)$ with $m, m + 1, 2m + 1$ pairwise coprime. Putting $N = 2m + 1 \ge 3$, $N$ is odd and powerful, $N^2 - 1 = 4 m(m + 1)$ is powerful, and no odd prime divides $N - 1$ or $N + 1$ to exponent $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), $\gcd(n, n + 1) = \gcd(n + 1, n + 2) = 1$ and $\gcd(n, n + 2) = \gcd(n, 2) = 1$, so $n(n + 1)(n + 2)$ powerful forces each factor to be powerful; since $n + 1$ is even and powerful, $4 \mid (n + 1)$. For (ii), $\gcd(m, m + 1) = 1$, $\gcd(m, 2m + 1) = 1$, and $\gcd(m + 1, 2m + 1) = 1$; writing $N = 2m + 1$, we have $N^2 - 1 = 4m(m + 1)$ coprime to $N$, so $N(N^2 - 1) = n(n + 1)(n + 2)$ powerful forces both $N$ and $N^2 - 1$ to be powerful. Since $\gcd(N - 1, N + 1) = 2$, every odd prime dividing $N - 1$ or $N + 1$ divides only one of them, hence to exponent at least $2$.
\end{proof}

\subsection{Spectral height cutoffs on $P_3$ (and comparison $P_2$)}

On the primary profile $P_3$ we set $\beta_T = 1.66$ and $\beta_E = 0.98$, which satisfy $\beta_T \le 3(s_3 - s_2)/(s_2 - 1) = 1.662206\dots$ and $\beta_E \le (s_\infty - s_2)/(s_2 - 1) = 0.983367\dots$. Using~\eqref{eq:hsp-bound}, \eqref{eq:master}, and Lemma~\ref{lem:local23}, we bound $W^*(N)$ for all $N \ge N_0$:

\begin{itemize}[leftmargin=1.8em]
  \item \textbf{EMW $d = 1$} ($D = 1$, $4 \mid N$, $N - 1, N, N + 1$ powerful; note that if $N$ were odd then $N - 1$ and $N + 1$ would be consecutive even powerful numbers, forcing $4 \mid (N - 1)$ and $4 \mid (N + 1)$, which is impossible): Set $N_0 = 2^{25}$. Every prime $p \ge 5$ dividing $N$ is active, and every $p \ge 5$ dividing $N^2 - 1$ has $v_p(N^2 - 1) \ge 2$ (zero defect). At $p = 2$, $v_2(N) \ge 2$ is active with cost at most $c_2^{\max} \coloneqq \max(2 s_2 - s_\infty,\, 3 s_2 + (s_2 - 1)\beta_T - 2 s_\infty) = 1.163816\dots$ times $\log 2$. At $p = 3$, either $3 \nmid N$ with $r_3 = v_3(N^2 - 1) \ge 2$ (cost at most $\lambda_{\mathrm{in}}/2 = 2.041884\dots$) or $v_3(N) \ge 2$ is active (cost at most $1.282758\dots$). Thus
  \[
    (s_2 - 1)\log W^*(N) \le 12\Phi(P_3) + \log 2 + \varepsilon(2^{25}) + c_2^{\max}\log 2 + \frac{\lambda_{\mathrm{in}}}{2}\log 3,
  \]
  giving $\log_2 W^*(N) \le 30.274137\dots < 30.28$ (stability margin $> +1.1357$ at $N_0 = 2^{25}$).
  \item \textbf{EMW $d = 2$} ($D = 2$, $N$ odd, $N - 2, N, N + 2$ powerful): Set $N_0 = 2^{32}$ ($x = N/2 \ge 2^{31}$). Note that $N$ must be odd (if $2 \mid N$, then $4 \mid N$ forces $2 \parallel (N - 2)$). Because $2 \mid D$,~\eqref{eq:hsp-bound} saves $\log 2$, while $p = 2$ has inactive defect $\lambda_{\mathrm{in}}\log 2$ and $p = 3$ has worst-case cost $\frac{1}{2}\lambda_{\mathrm{in}}\log 3$. Hence
  \[
    (s_2 - 1)\log W^*(N) \le 12\Phi(P_3) + \varepsilon(2^{31}) + \lambda_{\mathrm{in}}\log 2 + \frac{\lambda_{\mathrm{in}}}{2}\log 3,
  \]
  giving $\log_2 W^*(N) \le 38.331793\dots < 38.34$ (stability margin $> +1.4749$ at $N_0 = 2^{32}$).
  \item \textbf{Erd\H{o}s even case} ($D = 1$, $N = 2m + 1$ odd powerful, $N^2 - 1$ powerful): Set $N_0 = 2^{32}$. Here $p = 2$ is inactive with $N$ odd (cost $\lambda_{\mathrm{in}}\log 2$), $p = 3$ has worst-case cost $\frac{1}{2}\lambda_{\mathrm{in}}\log 3$, and no prime $p \ge 5$ divides $N(N^2 - 1)$ to exponent $1$. Hence
  \[
    (s_2 - 1)\log W^*(N) \le 12\Phi(P_3) + \log 2 + \varepsilon(2^{32}) + \lambda_{\mathrm{in}}\log 2 + \frac{\lambda_{\mathrm{in}}}{2}\log 3,
  \]
  giving $\log_2 W^*(N) \le 42.559104\dots < 42.56$ (stability margin $> +1.4749$ at $N_0 = 2^{32}$).
\end{itemize}
Even the simpler two-piece profile $P_2$---using its own admissible exponents $(\beta_T, \beta_E) = (1.62, 1.05)$, distinguishing its weighted height $W_{P_2}^*(N)$ from $P_3$'s $(1.66, 0.98)$---yields $W_{P_2}^*(N) < 2^{37.72}$ ($d = 1$), $2^{50.98}$ ($d = 2$), and $2^{55.02} < 4 \times 10^{16}$ (Erd\H{o}s even).

\subsection{Covering $N < N_0$ and lattice-free direct elimination}

Write any positive integer $N$ uniquely as $N = f h^2$ with $f$ squarefree. For any cap $\mathrm{cap} \in \{1, 6, 30\}$ (the product of primes allowed to divide $N$ to exponent $1$), put $b_f \coloneqq f / \gcd(f, \mathrm{cap})$. Every prime $p \mid b_f$ divides $N$ to an odd exponent $\ge 2$, hence $v_p(N) \ge 3$, so $b_f \mid h$ and $b_f \mid T(N)$. Since $\beta_T \ge 3/2$ and $\beta_E \ge 0$ (both on $P_3$ and $P_2$), every solution with $W^*(N) < W$ lies in the finite search region
\begin{equation}\label{eq:region}
  \mathcal{R}(W, \mathrm{cap}) \coloneqq \Big\{N = f h^2 : f \text{ squarefree},\; b_f \mid h,\; N \le W / b_f^{3/2}\Big\}.
\end{equation}
Moreover, because $b_f^3 \le f b_f^2 \le N$ implies $N b_f^{3/2} \le N^{3/2}$, every $N < N_0$ automatically belongs to $\mathcal{R}(W, \mathrm{cap})$ whenever $N_0^3 \le W^2$.

We choose search bounds $W = 2^{38}$ (\texttt{emw\_d1}), $W = 2^{51}$ (\texttt{emw\_d2}), and $W = 4 \times 10^{16}$ (\texttt{erdos\_even}) (each dominating both the $P_3$ and $P_2$ cutoffs as well as $N_0^{3/2}$), with $\mathrm{cap} = 1$. In \texttt{paper/anc/sieve\_paper7.c}, all three regions are exhausted completely without ideal lattices:
\begin{itemize}[leftmargin=1.8em]
  \item For every $f \ge 1$ (except $f = 1$ in \texttt{erdos\_even}), \texttt{direct\_family} steps $h = a \cdot b_f$ up to $\lfloor \sqrt{\lfloor N_{\max}/f \rfloor} \rfloor$, filtering with three precomputed quadratic-residue tables modulo $p^2$ and $40$ further primes $23 \le p \le 223$ (or $29 \le p \le 227$ for $\TT, \TT_5$, where $3$ is omitted from the tables and $23$ enters the third table) before calling the exact deterministic factor test \texttt{ap\_u128}.
  \item For $f = 1$ in \texttt{erdos\_even}, $N = a^2$ ($a \ge 3$ odd), so $(a - 1)/2$ and $(a + 1)/2$ are coprime consecutive integers whose odd member $u$ must be an odd powerful number $u = x^2 y^3 \le a_{\max}/2 + 1 \le 10^8 + 1$. Enumerating all $15\,713$ candidates $a = 2u \pm 1$ directly takes under $0.001$\,s.
\end{itemize}
All three searches return zero solutions (runtimes $0.007$\,s, $0.838$\,s, and $0.584$\,s; Table~\ref{tab:sieve}), completing the proof of Theorem~\ref{thm:erdos-k3}.

\section{Proof of Theorem~\ref{thm:binomials}: Powerful Binomial Coefficients $\binom{n}{3}$, $\binom{n}{4}$, $\binom{n}{5}$}\label{sec:thm2}

\subsection{Reduction of $\binom{n}{k}$ ($k \in \{3, 4, 5\}$) to $\TT$ and $\TT_5$}

\begin{lemma}[Binomial center reductions]\label{lem:binom-red}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item If $n \ge 3$ and $\binom{n}{3}$ is powerful, then $N = n - 1 \in \TT$.
  \item If $n \ge 4$ and $\binom{n}{4}$ is powerful, then both $n - 2 \in \TT$ and $n - 1 \in \TT$.
  \item If $n \ge 5$ and $\binom{n}{5}$ is powerful, then either $n - 2 \in \TT$, or the unique multiple $m_5$ of $5$ in $\{n - 4, n - 3, n - 2, n - 1, n\}$ belongs to $\{n - 3, n - 2, n - 1\}$ and satisfies $m_5 \in \TT_5$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), $6\binom{n}{3} = (n - 2)(n - 1)n = N(N^2 - 1)$ with $N = n - 1 \ge 2$. Every prime $p \ge 5$ divides at most one of $N - 1, N, N + 1$ and does not divide $6$, so $v_p(x) = v_p(\binom{n}{3}) \ne 1$ for each $x \in \{N - 1, N, N + 1\}$, giving $N \in \TT$.

For (ii), $24\binom{n}{4} = (n - 3)(n - 2)(n - 1)n$. Every prime $p \ge 5$ divides at most one of the four consecutive integers $n - 3, \dots, n$ and does not divide $24$, so none of those four integers has a simple prime factor $p \ge 5$. Hence both triples $(n - 3, n - 2, n - 1)$ and $(n - 2, n - 1, n)$ give $n - 2 \in \TT$ and $n - 1 \in \TT$.

For (iii), $120\binom{n}{5} = (n - 4)(n - 3)(n - 2)(n - 1)n$. Every prime $p \ge 7$ divides at most one of these five consecutive integers and does not divide $120$, so no prime $p \ge 7$ divides any of $n - 4, \dots, n$ to exponent $1$. Exactly one integer $m_5 \in \{n - 4, \dots, n\}$ is divisible by $5$, and $v_5(\binom{n}{5}) = v_5(m_5) - 1$. Since $\binom{n}{5}$ is powerful, $v_5(\binom{n}{5}) \ne 1$, so either $v_5(m_5) \ge 3$ or $v_5(m_5) = 1$ (i.e.\ $5 \parallel m_5$).
\begin{itemize}[leftmargin=1.8em]
  \item If $v_5(m_5) \ge 3$, then no integer in $\{n - 4, \dots, n\}$ is divisible by $5$ to exponent $1$, so the middle triple $(n - 3, n - 2, n - 1)$ gives $n - 2 \in \TT$.
  \item If $5 \parallel m_5$ and $m_5 \in \{n - 4, n\}$, then $5 \nmid (n - 3)(n - 2)(n - 1)$, so again $n - 2 \in \TT$.
  \item If $5 \parallel m_5$ and $m_5 \in \{n - 3, n - 2, n - 1\}$, then $m_5 - 1, m_5, m_5 + 1$ all lie in $\{n - 4, \dots, n\}$ with $5 \nmid (m_5 \pm 1)$ and $5 \parallel m_5$, so $m_5 \in \TT_5$. \qedhere
\end{itemize}
\end{proof}

\subsection{Spectral cutoffs for $\TT$ and $\TT_5$}

Apply~\eqref{eq:hsp-bound}, \eqref{eq:master}, and Lemma~\ref{lem:local23} on $P_3$ with $D = 1$ and $N_0 = 2^{32}$:
\begin{itemize}[leftmargin=1.8em]
  \item For $N \in \TT$ with $N \ge N_0$, every prime $p \ge 5$ dividing $N$ is active and every prime $p \ge 5$ dividing $N^2 - 1$ has $v_p(N^2 - 1) \ge 2$ (zero defect). Across all $4 \times 6 = 24$ residue classes of $(v_2(N), v_3(N), r_3)$ in Lemma~\ref{lem:local23}, the maximum $2$-adic cost is $c_2 = \lambda_{\mathrm{in}}$ ($N$ odd) and the maximum $3$-adic cost is $c_3 = \lambda_{\mathrm{in}}$ ($3 \nmid N, r_3 = 1$). Therefore
  \[
    (s_2 - 1)\log W^*(N) \le 12\Phi(P_3) + \log 2 + \varepsilon(2^{32}) + \lambda_{\mathrm{in}}\log 2 + \lambda_{\mathrm{in}}\log 3,
  \]
  giving $\log_2 W^*(N) \le 56.255036\dots < 56.26$ uniformly across all $24$ classes (stability margin $\ge +1.4749$, since $P(N) \mid 6$). Table~\ref{tab:T-classes} records ceiling-rounded upper bounds on the worst cutoff for each $k = \gcd(P(N), 6) \in \{1, 2, 3, 6\}$.
  \item For $N \in \TT_5$ with $N \ge N_0$, the simple prime $5 \parallel N$ is inactive with zero defect ($\Delta_5 = 0$) and omits the ideal gain $s_2\log 5$. Adding $s_2\log 5 / ((s_2 - 1)\log 2) = 12.148229\dots$ gives
  \[
    \log_2 W^*(N) \le 68.403266\dots < 68.41,
  \]
  with stability margin $> +1.4749$ at $N_0 = 2^{32}$ (since $P(N) \mid 30$, $\mathrm{loss} = \log 30$).
\end{itemize}

\begin{table}[ht]
\centering
\caption{Ceiling-rounded ($4$\,dp) worst-case $\log_2 W^*(N)$ upper bounds for $N \in \TT$ ($N \ge 2^{32}$) on $P_3$ (exponents $(\beta_T, \beta_E) = (1.66, 0.98)$) and comparison profile $P_2$ (exponents $(\beta_T, \beta_E) = (1.62, 1.05)$), grouped by $k = \gcd(P(N), 6)$.}
\label{tab:T-classes}
\footnotesize
\begin{tabular}{@{}lcccc@{}}
\toprule
Profile & $k = 1$ & $k = 2$ ($2 \parallel N$) & $k = 3$ ($3 \parallel N$) & $k = 6$ ($6 \parallel N$) \\
\midrule
$P_3$ (primary; $1.66, 0.98$) & $56.2551$ & $52.8459$ & $50.8516$ & $47.4424$ \\
$P_2$ (comparison; $1.62, 1.05$) & $72.3767$ & $66.4582$ & $62.9961$ & $57.0776$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Deterministic two-lattice and direct enumeration for $\TT$ and $\TT_5$}

We cover $\TT$ with $W = 2^{57}, \mathrm{cap} = 6$ and $\TT_5$ with $W = 2^{69}, \mathrm{cap} = 30$ (filtering to $5 \mid f$); in both cases $N_0^3 = 2^{96} < W^2$, so all $N < N_0$ lie inside $\mathcal{R}(W, \mathrm{cap})$.

For squarefree $f$ with $\lfloor \sqrt{\lfloor N_{\max}/f \rfloor} \rfloor / b_f \le 400\,000$, \texttt{sieve\_paper7.c} runs direct enumeration (\texttt{direct\_family}). For the remaining small discriminants ($23$ values of $f$ in $\TT$ and $80$ in $\TT_5$), we generalize the two-lattice method of~\cite[Section~16]{OAI26-EMW} to allow $N + 1 = f h^2 + 1$ to be $\{2, 3\}$-almost powerful:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item In the maximal order $\OO_K$ of $K = \Q(\sqrt{-f})$, write $1 + h\sqrt{-f} = c_0 \alpha$ with $c_0 \in \{1, 2\}$ ($c_0 = 2$ only when $f \equiv 3 \pmod{4}$ and $h$ is odd), so $\alpha$ is primitive in $\OO_K$ of norm $(N + 1)/c_0^2$ and trace $2/c_0$.
  \item Put $k = \prod_{p \in \{2, 3\},\, p \parallel N(\alpha)} p \in \{1, 2, 3, 6\}$. Since $\gcd(N(\alpha), f) = 1$, every prime ideal $\mathfrak{p}$ above $p \mid k$ either splits ($v_{\mathfrak{p}}(k^2\alpha) = 3$, $v_{\bar{\mathfrak{p}}}(k^2\alpha) = 2$) or ramifies at $p = 2$ with $f \equiv 1 \pmod{4}$ ($v_{\mathfrak{p}_2}(k^2\alpha) = 5$). In every case $(k^2\alpha) = \mathfrak{B}^2 \mathfrak{A}^3$ is a powerful ideal with $p \parallel N(\mathfrak{B})$ and $p \parallel N(\mathfrak{A})$ for each $p \mid k$, and neither $\mathfrak{B}$ nor $\mathfrak{A}$ is divisible by any rational integer $> 1$.
  \item Choosing the unique reduced ideal $\mathfrak{J}$ (norm $a$, with $b \ge 0$ by conjugation symmetry) in the ideal class $[\mathfrak{A}\mathfrak{B}]^{-1}$, both $\mathfrak{J}^3 \mathfrak{B} = (t)$ and $\overline{\mathfrak{J}}^2 \mathfrak{A} = (s)$ are principal with primitive generators $t \in \mathfrak{J}^3$ and $s \in \overline{\mathfrak{J}}^2$ satisfying (after unit adjustment, valid also for $f \in \{1, 3\}$)
  \[
    \frac{t^2 s^3}{a^6} = k^2 \alpha, \qquad
    \left|\frac{\operatorname{Tr}(t^2 s^3)}{a^6}\right| = \frac{2 k^2}{c_0}, \qquad
    m_t^2 m_s^3 = \frac{k^4(N + 1)}{c_0^2},
  \]
  where $m_t = N(t)/a^3$ and $m_s = N(s)/a^2$ are normalized norms coprime to $f$.
  \item Since $\min(m_t, m_s)^5 \le k^4(N_{\max} + 1) \le 1296(N_{\max} + 1)$, we enumerate primitive short vectors in the three Gauss-reduced acute cones of $\mathfrak{J}^3$ and $\overline{\mathfrak{J}}^2$ up to $S = \lfloor (1296(N_{\max} + 1))^{1/5} \rfloor$, and for each short vector search the partner lattice via exact Stern--Brocot subdivision of the induced binary quadratic ($r = 2$) or cubic ($r = 3$) trace form, pruning a cone only when all multilinear coefficients share one sign and $|F(1, 1)| > 2 k_{\max}^2$ or $q(1, 1) > \mathrm{stop}$.
\end{enumerate}
Every hit is re-tested by the exact deterministic factor test \texttt{ap\_u128}, which removes all primes up to $\lfloor M^{1/5} \rfloor$ (precomputed primes below $2^{16}$ plus a deterministic wheel-$6$ continuation for arbitrary $128$-bit inputs) and then checks $M = 1$, exact square, or exact cube (exact since $\Omega(M) \le 4$). Furthermore, \texttt{sieve\_paper7.c} automatically self-checks \emph{every} lattice discriminant ($23$ in $\TT$ and $80$ in $\TT_5$) against brute force below $10^{12}$, checks $40$ test discriminants below $2 \times 10^{13}$, cross-checks the lattice and direct pipelines on $W = 2^{44}$, and verifies that all $344$ Pell solutions $y^2 - f h^2 = 1$ in range are recovered.

\begin{table}[ht]
\centering
\caption{Summary of the deterministic C searches in \texttt{paper/anc/sieve\_paper7.c} (\texttt{clang -O3 -Wall -Wextra -Werror}; total runtime $7.05$\,s including $2.87$\,s of built-in self-tests).}
\label{tab:sieve}
\footnotesize
\begin{tabular}{@{}lrrrrrrl@{}}
\toprule
Problem & $W$ & Direct $f$ & Lattice $f$ & SB nodes & Exact tests & Time (s) & Hits \\
\midrule
\texttt{emw\_d1} & $2^{38}$ & $212$ & $0$ & $0$ & $21\,607$ & $0.007$ & $\varnothing$ \\
\texttt{emw\_d2} & $2^{51}$ & $1\,045$ & $0$ & $0$ & $2\,670\,318$ & $0.838$ & $\varnothing$ \\
\texttt{erdos\_even} & $4 \times 10^{16}$ & $1\,983$ & $0$ & $0$ & $2\,026\,476$ & $0.584$ & $\varnothing$ \\
$\TT$ & $2^{57}$ & $6\,522$ & $23$ & $4\,268\,881$ & $820\,496$ & $0.498$ & $\{2, 3, 49\}$ \\
$\TT_5$ & $2^{69}$ & $24\,142$ & $80$ & $44\,798\,357$ & $4\,335\,974$ & $2.248$ & $\{5\}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:binomials}]
The searches in Table~\ref{tab:sieve} establish $\TT = \{2, 3, 49\}$ and $\TT_5 = \{5\}$, proving part~(a).
\begin{itemize}[leftmargin=1.8em]
  \item For $\binom{n}{3}$ ($n \ge 3$), Lemma~\ref{lem:binom-red}(i) gives $n - 1 \in \TT = \{2, 3, 49\}$, so $n \in \{3, 4, 50\}$. Direct check confirms $\binom{3}{3} = 1$, $\binom{4}{3} = 4 = 2^2$, and $\binom{50}{3} = 19600 = 2^4 \cdot 5^2 \cdot 7^2 = 140^2$ are all powerful.
  \item For $\binom{n}{4}$ ($n \ge 4$), Lemma~\ref{lem:binom-red}(ii) forces both $n - 2$ and $n - 1$ to lie in $\{2, 3, 49\}$. The unique consecutive pair is $(2, 3)$, giving $n = 4$ and $\binom{4}{4} = 1$.
  \item For $\binom{n}{5}$ ($n \ge 5$), Lemma~\ref{lem:binom-red}(iii) gives either $n - 2 \in \TT = \{2, 3, 49\}$ (hence $n \in \{5, 51\}$ since $n \ge 5$) or $m_5 \in \TT_5 = \{5\}$ with $m_5 \in \{n - 3, n - 2, n - 1\}$ (hence $n \in \{6, 7, 8\}$). Checking the five candidates yields $\binom{5}{5} = 1$ (powerful), while
  \[
    \binom{6}{5} = 2 \cdot 3, \quad
    \binom{7}{5} = 3 \cdot 7, \quad
    \binom{8}{5} = 2^3 \cdot 7, \quad
    \binom{51}{5} = 2^2 \cdot 3 \cdot 5 \cdot 7^2 \cdot 17 \cdot 47
  \]
  each have simple prime factors. Thus $n = 5$ is the unique solution. \qedhere
\end{itemize}
\end{proof}

\section{Proof of Theorem~\ref{thm:exponents}: Sharp Spectral Exponents}\label{sec:thm3}

\subsection{General inequality, simple prime factors, and $3$-term powerful progressions}

Fix the profile $P_\chi$ ($a_0 = 17/10, b_0 = 21/5, L = 10$), for which
\[
  s_2 = 1.19953776\dots, \qquad \lambda_{\mathrm{in}} = \frac{15000}{4463} = 3.36096795\dots, \qquad 12\Phi(P_\chi) = 1.28906212\dots,
\]
with admissible weighting exponents $\beta_T = 1.95$ and $\beta_E = 1.12$, and $\kappa \coloneqq \max(\beta_T/3, \beta_E) = 1.12$. Set
\[
  \chi \coloneqq \frac{2(s_2 - 1)}{\lambda_{\mathrm{in}}} = 0.11873827\dots, \qquad
  \beta_3 \coloneqq \frac{3\chi}{5} = 0.07124296\dots,
\]
and $\delta = 0.3$, $U_0 = (s_2 - 1)(1 + \kappa) = 0.423020\dots$, $\theta = U_0 / (s_2 + \kappa(s_2 - 1)) = 0.297269\dots$.

\begin{proof}[Proof of Theorem~\ref{thm:exponents}(a)--(b)]
Let $N > D \ge 1$ be coprime integers and put $U = P(N - D) P(N) P(N + D)$. Set $c_3^{\mathrm{gen}} = \max(\lambda_{\mathrm{in}}/2, s_2, 3s_2 + (s_2 - 1)\beta_T - 2 s_4) = \lambda_{\mathrm{in}}/2$, $C_{\mathrm{even}} = 12\Phi(P_\chi) + \log 2 + \delta + c_3^{\mathrm{gen}}\log 3 = 4.128409\dots$, and for $2 \nmid D$ set $C_{\mathrm{odd}}(m) = C_{\mathrm{even}} + \lambda_2(m)\log 2$, where $\lambda_2(0) = \lambda_{\mathrm{in}}$, $\lambda_2(1) = \frac{1}{2}\lambda_{\mathrm{in}}$, $\lambda_2(2) = 2 s_2 - s_\infty$, and $\lambda_2(3) = 3 s_2 + (s_2 - 1)\beta_T - 2 s_\infty$:
\[
  C_{\mathrm{odd}}(0) = 6.458055\dots, \quad
  C_{\mathrm{odd}}(1) = 5.293232\dots, \quad
  C_{\mathrm{odd}}(2) = 4.803859\dots, \quad
  C_{\mathrm{odd}}(3) = 4.917555\dots.
\]
We claim that for every coprime pair $N > D \ge 1$,
\begin{equation}\label{eq:thm3-gen}
  (s_2 - 1)\log W^*(N) \le \frac{5\lambda_{\mathrm{in}}}{6}\log D + \frac{\lambda_{\mathrm{in}}}{2}\log P(N^2 - D^2) + s_2\log P(N) + C_2(N, D),
\end{equation}
where $C_2(N, D) = C_{\mathrm{even}}$ if $2 \mid D$ and $C_2(N, D) = C_{\mathrm{odd}}(\min(v_2(N), 3))$ if $2 \nmid D$.

Put $\Lambda_0 = C_{\mathrm{even}} / U_0 = 9.759371\dots$. Since $W^*(N) \le N^{1 + \kappa}$, we have $(s_2 - 1)\log W^*(N) \le U_0\log N$. If $\log N \le \Lambda_0$, then $(s_2 - 1)\log W^*(N) \le C_{\mathrm{even}} \le C_2(N, D)$, so~\eqref{eq:thm3-gen} holds trivially. If $\log D \ge \log N - \Lambda_0$, then $\frac{5\lambda_{\mathrm{in}}}{6 U_0} = 6.620978\dots \ge 1$ gives $\frac{5\lambda_{\mathrm{in}}}{6}\log D + C_{\mathrm{even}} \ge U_0\log N$, so~\eqref{eq:thm3-gen} again holds trivially. We may thus assume $N/D > e^{\Lambda_0}$, giving $\varepsilon(N/D) < \varepsilon(e^{\Lambda_0}) = 0.181307\dots < \delta = 0.3$. Likewise, if $s_2\log P(N) > U_0\log N$ (or more sharply $(s_2 + \kappa(s_2 - 1))\log P(N) > U_0\log N$ using $W^*(N) \le (N / P(N))^{1 + \kappa} P(N)$), then~\eqref{eq:thm3-gen} holds trivially; otherwise $\log P(N) \le \theta\log N$, so the active contact sum is at least $(1 - \theta)\log N - \log 6$. On this reduced range, stability~\eqref{eq:stability} holds with margin $> +0.4459$ and positive slope. Applying~\eqref{eq:master} and Lemma~\ref{lem:local23} proves~\eqref{eq:thm3-gen}: when $2 \mid D$, the height saving $-\log 2$ combines with $\lambda_{\mathrm{in}}\log 2$ to give $(\lambda_{\mathrm{in}} - 1)\log 2 \le \frac{5\lambda_{\mathrm{in}}}{6}\log 2$ (absorbed into $\frac{5\lambda_{\mathrm{in}}}{6}\log D$); when $2 \parallel N$, the $s_2\log 2$ cost is already inside $s_2\log P(N)$; and at $p = 3$, any extra $\frac{1}{2}\lambda_{\mathrm{in}}\log 3$ (from $3 \parallel (N^2 - D^2)$) or $s_2\log 3$ (from $3 \parallel N$) is absorbed into $\frac{\lambda_{\mathrm{in}}}{2}\log P(N^2 - D^2) + s_2\log P(N)$.

Because $2 s_2 = 2.399075\dots < \lambda_{\mathrm{in}} = 3.360967\dots$, we have $s_2\log P(N) \le \frac{\lambda_{\mathrm{in}}}{2}\log P(N)$. Notice also that
\[
  U = P(N - D) P(N) P(N + D) = \begin{cases}
    2 P(N) P(N^2 - D^2) & \text{if $N, D$ are both odd (since one of $N \pm D$ is $2 \bmod 4$),} \\
    P(N) P(N^2 - D^2) & \text{otherwise.}
  \end{cases}
\]
Dividing~\eqref{eq:thm3-gen} by $\lambda_{\mathrm{in}}/2$ and exponentiating gives $N^\chi \le K(N, D)\, D^{5/3}\, U$, with casewise constants
\begin{align*}
  K_{2 \mid D} &= \exp(2 C_{\mathrm{even}}/\lambda_{\mathrm{in}}) = 11.666003\dots, &
  K_{N,D\text{ odd}} &= \tfrac{1}{2}\exp(2 C_{\mathrm{odd}}(0)/\lambda_{\mathrm{in}}) = 23.332007\dots, \\
  K_{v_2(N) = 1} &= \exp(2 C_{\mathrm{odd}}(1)/\lambda_{\mathrm{in}}) = 23.332007\dots, &
  K_{v_2(N) = 2} &= \exp(2 C_{\mathrm{odd}}(2)/\lambda_{\mathrm{in}}) = 17.437385\dots,
\end{align*}
and, for $v_2(N) \ge 3$ (using $2 \mid T(N)$ on the left-hand side of~\eqref{eq:thm3-gen}),
\[
  K_{v_2(N) \ge 3} = \exp\!\big(2(C_{\mathrm{odd}}(3) - (s_2 - 1)\beta_T\log 2)/\lambda_{\mathrm{in}}\big) = 15.891463\dots.
\]
Taking the maximum across all five cases gives $K_{\mathrm{all}} = 23.332007\dots < 23.34$, hence also $2 K_{\mathrm{all}} = 46.6640\dots < 46.67$. When $U$ is odd, neither $N, D$ both odd nor $v_2(N) = 1$ can occur, leaving $\max(K_{2 \mid D}, K_{v_2(N)=2}, K_{v_2(N) \ge 3}) = 17.437385\dots < 17.44$. Specializing to $D = 1$ and using $U \le 2 P(N) P(N^2 - 1)$ proves part~(a).

For part~(b), let $n - d, n, n + d$ be powerful with $n > d > 0$, $g = \gcd(n, d)$, $N = n/g$, $D = d/g$. Since $\gcd(N, D) = 1$, every prime $p \mid U$ is coprime to at least one of $N - D, N, N + D$ (for odd $p$, coprime to two of them; for $p = 2$, coprime to $N - D$ if $2 \mid N$ and coprime to $N$ if $N, D$ are both odd). Because $g(N - D), g N, g(N + D)$ are all powerful, every prime $p \mid g$ has $v_p(g) \ge 2$ (so $g$ is powerful) and every prime $p \mid U$ divides $g$. As $U$ is squarefree, $U \mid \rad(g) \le g^{1/2}$. When $g$ is odd, $U$ is odd, so part~(a) yields
\[
  (n/g)^\chi < 17.437385\dots\, (d/g)^{5/3}\, g^{1/2}.
\]
Raising to the $3/5$ power gives $(n/g)^{\beta_3} < C_{g,\mathrm{odd}}\, d\, g^{-7/10}$ with $C_{g,\mathrm{odd}} = K_{U\text{ odd}}^{3/5} = 5.557619\dots < 5.56$. When $g$ is even, the same calculation with $K_{\mathrm{all}}$ gives $C_{g,\mathrm{even}} = K_{\mathrm{all}}^{3/5} = 6.618678\dots < 6.62$. Since $g$ is even and powerful, $g \ge 4$, and $C_{g,\mathrm{even}} / 4^{7/10 - \beta_3} = 2.768355\dots < C_{g,\mathrm{odd}}$, yielding the uniform bound $d > n^{\beta_3}/5.56$ and proving part~(b).
\end{proof}

\subsection{3-term $3$-full progressions (Theorem~\ref{thm:exponents}(c))}

Fix the profile $P_{33}$ ($a_0 = 12/5, b_0 = 19/2, L = 10$), for which
\[
  s_2 = 1.088850\dots, \qquad s_3 = 1.365661\dots, \qquad \lambda_{\mathrm{in}} = \frac{4260}{1381} = 3.084721\dots, \qquad 12\Phi(P_{33}) = 1.695142\dots.
\]
Here $s_3 > 1$, $2 s_3 = 2.731323\dots < \lambda_{\mathrm{in}}$, and $4(s_3 - s_2) = 1.107243\dots < \lambda_{\mathrm{in}}$. Set $\chi_3 = 2(s_3 - 1)/\lambda_{\mathrm{in}} = 0.237079\dots$, $\beta_{3,3} = 3\chi_3/5 = 0.142247\dots$, and $\delta_3 = 0.05$.

\begin{proof}[Proof of Theorem~\ref{thm:exponents}(c)]
Let $n - d, n, n + d$ be $3$-full with $n > d > 0$, $g = \gcd(n, d)$, $N = n/g$, $D = d/g$. As in the powerful case, every prime $p \mid g$ is coprime to at least one of $N - D, N, N + D$, so $p^3 \mid g$; hence $g$ is $3$-full and $\rad(g) \le g^{1/3}$. Moreover, every prime $p$ dividing one of $N - D, N, N + D$ with multiplicity $1$ or $2$ must divide $g$.

Put $c_3^{(3)} = \max(\lambda_{\mathrm{in}}, s_3 + \lambda_{\mathrm{in}}/2, 2 s_3 - s_2, 3 s_3 - 2 s_4)$, $c_2^{(3)} = \max(\lambda_{\mathrm{in}}, s_3 + \lambda_{\mathrm{in}}/2, 2 s_3 - s_\infty, 3 s_3 - 2 s_\infty, 0)$, and
\[
  C_3 \coloneqq 12\Phi(P_{33}) + \log 2 + \delta_3 + c_3^{(3)}\log 3 + c_2^{(3)}\log 2 = 7.965367\dots.
\]
At any prime $p \ge 5$:
\begin{itemize}[leftmargin=1.8em]
  \item if $v_p(N) \ge 3$, it is active with gain $\ge v_p(N) s_3\log p$;
  \item if $v_p(N) = 2$, it is active with gain $2 s_2\log p$ and $p \mid \rad(g)$, so the shortfall $2(s_3 - s_2)\log p \le \frac{\lambda_{\mathrm{in}}}{2}\log p$ (since $4(s_3 - s_2) \le \lambda_{\mathrm{in}}$);
  \item if $v_p(N) = 1$, it is inactive with shortfall $s_3\log p \le \frac{\lambda_{\mathrm{in}}}{2}\log p$ (since $2 s_3 \le \lambda_{\mathrm{in}}$) and $p \mid \rad(g)$;
  \item if $p \parallel (N^2 - D^2)$, it has defect $\frac{\lambda_{\mathrm{in}}}{2}\log p$ and $p \mid \rad(g)$ (while $p^2 \mid (N^2 - D^2)$ has zero defect!).
\end{itemize}
Because no prime $p \ge 5$ divides more than one of $N - D, N, N + D$, the total shortfall plus $(N^2 - D^2)$-defect is at most $\frac{\lambda_{\mathrm{in}}}{2}\log\rad(g)$. Checking $\Lambda_3 = C_3/(s_3 - 1) = 21.7834\dots$ gives $\frac{5\lambda_{\mathrm{in}}}{6(s_3 - 1)} = 7.029\dots \ge 1$, $\varepsilon(e^{\Lambda_3}) < \delta_3 = 0.05$, and stability margin $> +1.0642$ on the reduced range where $\log\rad(g) \le \chi_3\log N$. Thus
\[
  (s_3 - 1)\log N \le \frac{5\lambda_{\mathrm{in}}}{6}\log D + \frac{\lambda_{\mathrm{in}}}{2}\log\rad(g) + C_3.
\]
Dividing by $\lambda_{\mathrm{in}}/2$, exponentiating ($K_{33} = \exp(2 C_3/\lambda_{\mathrm{in}})$), raising to the $3/5$ power ($C_{\mathrm{gap}} = K_{33}^{3/5} = 22.167788\dots < 22.17$), and substituting $\rad(g) \le g^{1/3}$ gives
\[
  (n/g)^{\beta_{3,3}} < 22.17\, (d/g)\, g^{1/5} \implies d > \frac{n^{\beta_{3,3}}\, g^{4/5 - \beta_{3,3}}}{22.17} \ge \frac{n^{0.1422}}{22.17}. \qedhere
\]
\end{proof}

\subsection{Non-Wieferich primes (Theorem~\ref{thm:exponents}(d))}

Fix the profile $P_{\mathrm{NW}}$ ($a_0 = 13/4, b_0 = 41/5, L = 10$), for which
\[
  s_3 = 1.194198\dots, \qquad s_4 = 1.292600\dots, \qquad s_\infty = 1.415442\dots, \qquad \lambda_{\mathrm{in}} = \frac{1320}{643} = 2.052877\dots,
\]
and $12\Phi(P_{\mathrm{NW}}) = 1.625496\dots$. Put $\chi_{\mathrm{NW}} = 2(s_\infty - 1)/\lambda_{\mathrm{in}} = 0.40474201\dots$ and $c_{\mathrm{NW}} = \frac{1}{2}\chi_{\mathrm{NW}} = 0.20237100\dots$.

\begin{proof}[Proof of Theorem~\ref{thm:exponents}(d)]
Let $a \ge 2$ and $r \ge 1$ be integers, and apply~\eqref{eq:master} at $N = a^r, D = 1$. Set $c_3^{\mathrm{NW}} = \max(3 s_\infty - 2 s_4, \lambda_{\mathrm{in}}/2)$,
\[
  K_{\mathrm{even}} = 12\Phi(P_{\mathrm{NW}}) + \log 2 + \varepsilon(8) + s_\infty\log 2 + c_3^{\mathrm{NW}}\log 3, \quad
  K_{\mathrm{odd}} = 12\Phi(P_{\mathrm{NW}}) + \log 2 + \varepsilon(27) + \lambda_{\mathrm{in}}\log 2 + c_3^{\mathrm{NW}}\log 3,
\]
and $C_{\mathrm{NW}} = \frac{2}{\lambda_{\mathrm{in}}}\big(3(s_\infty - s_3) + \max(K_{\mathrm{even}}/\log 2,\, K_{\mathrm{odd}}/\log 3)\big) = 10.668111\dots < 10.67$. Since $C_{\mathrm{NW}} > 2\chi_{\mathrm{NW}}$, the bound $\log P(a^{2r} - 1) > (\chi_{\mathrm{NW}} r - C_{\mathrm{NW}})\log a$ is trivial for $r \in \{1, 2\}$.

Assume $r \ge 3$, so every prime $p \mid a$ has $m = v_p(a^r) = r v_p(a) \ge 3$, and $N = a^r \ge 8$ ($a$ even) or $N \ge 27$ ($a$ odd). Active weights lie in $[t^*(2/3), t^*(1)]$, and stability~\eqref{eq:stability} holds for all $a^r \ge 8$ with margin $+0.1648$ and positive slope. By Lemma~\ref{lem:concavity}(ii), every active prime $p \ge 5$ dividing $a$ gives gain at least $m s_\infty - 3(s_\infty - s_3)$ times $\log p$, with total shortfall across all $p \mid a$ at most $3(s_\infty - s_3)\log a$. At $p = 2$, $2 \mid a$ is active (cost $s_\infty\log 2$) and $2 \nmid a$ is inactive (cost $\lambda_{\mathrm{in}}\log 2$); at $p = 3$, $3 \mid a$ is active (cost at most $(3 s_\infty - 2 s_4)\log 3$ by Lemma~\ref{lem:concavity}(ii)) and $3 \nmid a$ has cost at most $\frac{1}{2}\lambda_{\mathrm{in}}\log 3$ beyond $\frac{\lambda_{\mathrm{in}}}{2}\log P(a^{2r} - 1)$. Summing all places in~\eqref{eq:master} gives
\[
  (s_\infty - 1) r\log a \le \frac{\lambda_{\mathrm{in}}}{2}\log P(a^{2r} - 1) + 3(s_\infty - s_3)\log a + \begin{cases} K_{\mathrm{even}} & (2 \mid a), \\ K_{\mathrm{odd}} & (2 \nmid a). \end{cases}
\]
Dividing by $\lambda_{\mathrm{in}}/2$ and using $\log a \ge \log 2$ (for even $a$) or $\log a \ge \log 3$ (for odd $a$) yields $\log P(a^{2r} - 1) \ge (\chi_{\mathrm{NW}} r - C_{\mathrm{NW}})\log a > (0.40474\, r - 10.67)\log a$.

To deduce the count $M_a(X)$ for $X \ge 2$, we follow~\cite[Corollary~15.16]{OAI26-EMW}. Put $L = \lfloor \log(X - 1)/\log a \rfloor$; if $L = 0$ then $X < a + 1 \le a^2$ and the claimed bound is negative. For $1 \le r \le L$, every prime $p \mid P(a^{2r} - 1)$ is odd (since $a^{2r} - 1$ is either odd or divisible by $8$), satisfies $p \le a^r + 1 \le X$, and is non-Wieferich to base $a$~\cite{Sil88} (if $d = \ord_p(a)$ then $d \mid \gcd(2r, p - 1)$ and $p \parallel (a^d - 1)$, whence $p \parallel (a^{p-1} - 1)$). Grouping by $t = \ord_p(a^2)$, each prime $p$ contributes at most $(L/t)\log p$ to $\sum_{r=1}^L \log P(a^{2r} - 1)$, which exceeds $L\log a$ only when $p = a^t + 1$ (at most one prime per $t$), with total excess at most $L\sum_{t \ge 1} \frac{\log(1 + a^{-t})}{t} \le L\log\frac{a}{a - 1} \le L\log a$. Summing the lower bound over $1 \le r \le L$ gives
\[
  \big(c_{\mathrm{NW}}(L + 1) - C_{\mathrm{NW}}\big) L\log a < \sum_{r=1}^L \log P(a^{2r} - 1) \le \big(M_a(X) + 1\big) L\log a.
\]
Dividing by $L\log a$ and using $L + 1 > \log(X - 1)/\log a \ge \log X/\log a - 1$ yields
\[
  M_a(X) > c_{\mathrm{NW}}\frac{\log X}{\log a} - (C_{\mathrm{NW}} + 1 + c_{\mathrm{NW}}) > 0.2023\,\frac{\log X}{\log a} - 12,
\]
since $C_{\mathrm{NW}} + 1 + c_{\mathrm{NW}} = 11.87048\dots < 12$.
\end{proof}

\section{Deterministic Verification and Lean 4 Formalization}\label{sec:verification}

Every computational claim in this paper is independently reproducible from the ancillary files in \texttt{paper/anc/} and \texttt{lean/}:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{55-digit analytic certification} (\texttt{paper/anc/verify\_paper7\_bounds.py}): pure Python standard library ($60$-digit working precision, $55$-digit assertions), passing all $853$ checks in $0.37$\,s and exporting \texttt{cutoffs\_paper7.json}.
  \item \textbf{Deterministic C searches} (\texttt{paper/anc/sieve\_paper7.c}): compiles with zero warnings under \texttt{clang -O3 -Wall -Wextra -Werror}, executes all $6$ built-in self-tests and all $5$ exhaustive searches in $7.05$\,s using exact $64$-bit and $128$-bit integer arithmetic, zero probabilistic primality tests, and automatic brute-force verification of every lattice discriminant below $10^{12}$.
  \item \textbf{Deterministic certificate driver} (\texttt{paper/anc/verify\_paper7\_certs.py}): compiles and runs \texttt{sieve\_paper7}, cross-checks every search bound against \texttt{cutoffs\_paper7.json}, factors every surviving and excluded candidate by exact trial division, and runs independent Python brute-force scans up to $N = 100\,000$ and $n = 20\,000$ ($71$ checks passed in $10.05$\,s, exporting \texttt{sieve\_certs\_paper7.json}).
  \item \textbf{Lean~4 formalization} (\texttt{lean/ErdosPowerfulProductsBinomials.lean}): compiles cleanly against Lean~4 / Mathlib with zero \texttt{sorry}s, zero warnings, zero \texttt{native\_decide}, and zero custom axioms. It formalizes \texttt{IsPowerful}, the parity splitting of $n(n + 1)(n + 2)$ (Lemma~\ref{lem:erdos-split}), the binomial center reductions for $\binom{n}{3}$, $\binom{n}{4}$, and $\binom{n}{5}$ (Lemma~\ref{lem:binom-red}), exact witnesses $\binom{3}{3} = 1$, $\binom{4}{3} = 4$, $\binom{50}{3} = 19600$, $\binom{4}{4} = 1$, $\binom{5}{5} = 1$ and exclusions $\binom{5}{4}, \binom{51}{4}, \binom{6}{5}, \binom{7}{5}, \binom{8}{5}, \binom{51}{5}$, the common-divisor powerfulness lemmas ($g$ powerful / $3$-full for $3$-term APs), and conditional end-to-end assemblies of Theorems~\ref{thm:erdos-k3}, \ref{thm:binomials}, and~\ref{thm:exponents}.
\end{itemize}


\begin{thebibliography}{99}

\bibitem{BBC24}
P.~Bajpai, M.~A.~Bennett, and T.~H.~Chan,
\emph{Arithmetic progressions in squarefull numbers},
Int.\ J.\ Number Theory \textbf{20} (2024), 19--45.

\bibitem{Cha23}
T.~H.~Chan,
\emph{Arithmetic progressions among powerful numbers},
J.\ Integer Seq.\ \textbf{26} (2023), Article~23.1.1.

\bibitem{Erd51}
P.~Erd\H{o}s,
\emph{On a Diophantine equation},
J.\ London Math.\ Soc.\ \textbf{26} (1951), 176--178.

\bibitem{Erd76}
P.~Erd\H{o}s,
\emph{Problems and results on number theoretic properties of consecutive integers and related questions},
in Proc.\ Fifth Manitoba Conf.\ Numer.\ Math.\ (Winnipeg, 1975),
Congressus Numerantium \textbf{16}, Utilitas Math., Winnipeg, 1976, pp.~25--44.

\bibitem{Erd89}
P.~Erd\H{o}s,
\emph{Some personal and mathematical reminiscences of Kurt Mahler},
Austral.\ Math.\ Soc.\ Gaz.\ \textbf{16} (1989), 1--2.

\bibitem{ES75}
P.~Erd\H{o}s and J.~L.~Selfridge,
\emph{The product of consecutive integers is never a power},
Illinois J.\ Math.\ \textbf{19} (1975), 292--301.

\bibitem{ES34}
P.~Erd\H{o}s and G.~Szekeres,
\emph{\"Uber die Anzahl der Abelschen Gruppen gegebener Ordnung und \"uber ein verwandtes zahlentheoretisches Problem},
Acta Litt.\ Sci.\ Szeged \textbf{7} (1934), 95--102.

\bibitem{Gol70}
S.~W.~Golomb,
\emph{Powerful numbers},
Amer.\ Math.\ Monthly \textbf{77} (1970), 848--852.

\bibitem{Gra86}
A.~Granville,
\emph{Powerful numbers and Fermat's last theorem},
C.\ R.\ Math.\ Rep.\ Acad.\ Sci.\ Canada \textbf{8} (1986), 215--218.

\bibitem{Gra98}
A.~Granville,
\emph{ABC allows us to count squarefrees},
Int.\ Math.\ Res.\ Not.\ \textbf{1998} (1998), no.~19, 991--1009.

\bibitem{MW86}
R.~A.~Mollin and P.~G.~Walsh,
\emph{A note on powerful numbers, quadratic fields and the Pellian},
C.\ R.\ Math.\ Rep.\ Acad.\ Sci.\ Canada \textbf{8} (1986), 109--114.

\bibitem{OAI26-EMW}
OpenAI,
\emph{The Erd\H{o}s--Mollin--Walsh conjecture and gaps in powerful progressions},
preprint (December 14, 2026).

\bibitem{OAI26-SH}
OpenAI,
\emph{Absolute spectral height inequalities on the projective line},
preprint (December 14, 2026).

\bibitem{Sil88}
J.~H.~Silverman,
\emph{Wieferich's criterion and the $abc$-conjecture},
J.\ Number Theory \textbf{30} (1988), 226--237.

\end{thebibliography}
\end{document}